\documentclass[11pt,reqno]{amsart}
\newcommand{\postingdate}{December 29, 2026}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}

\title[The Halperin--Carlsson conjecture for $(\mathbb{Z}/p)^3$ and $T^4$]
{\boldmath The Halperin--Carlsson conjecture for $(\mathbb{Z}/p)^3$ and $T^4$}
\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{\postingdate}
\hypersetup{
  pdftitle={The Halperin--Carlsson conjecture for (Z/p)\textasciicircum 3 and T\textasciicircum 4},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2.1, \postingdate}
}

\begin{document}

\begin{abstract}
Let \(X\) be a nonempty finite CW complex. We prove that a free continuous
action of \((\Z/p)^3\) forces the total mod-\(p\) Betti number of \(X\) to
be at least eight for every prime \(p\). This includes the rank-three case
at every odd prime. More generally, the bound holds for every nonacyclic
perfect complex over the corresponding group algebra. We also give an independent vector-bundle proof that
an almost free \(T^4\)-action forces the total rational Betti number to be
at least sixteen, and establish the bound in the relative Sullivan model
formulation (a result proved earlier by Q.~Peng and P.~Wu in December~2026). The proofs use vector bundles on \(\PP^2\) and \(\PP^3\),
respectively. We give a diagonal quotient proof for free continuous
actions of the all-rank estimate announced by VandeBogert and Walker in
the finite simplicial setting. We also give the rank-eight construction
of Iyengar and Walker for the failure of the unrestricted \(2^r\) bound
for perfect complexes in odd characteristic.
\end{abstract}

\maketitle

\noindent\emph{Note on this version.} Version~2.1 (December~29, 2026;
succeeding Version~2, doi:10.5281/zenodo.25553804) credits the prior
December~12--13, 2026 Zenodo preprints of Q.~Peng and P.~Wu
\cite{PengWuTRC4,PengWuModP4} for the rank-four toral rank conjecture
(Theorems~\ref{thm:rational-space} and~\ref{thm:rational-model}) and for
the rank-four mod-\(p\) Carlsson conjecture at primes \(p\ge17\); our
proofs are independent, and Theorem~\ref{thm:finite} covers
\((\Z/p)^3\) at every prime \(p\) (including \(3\le p\le13\)). No theorem
or proof changed. Version~2 added exact locators in Sections~4 and~5, and
stated explicitly that the credit to VandeBogert's Corollary~C concerns
characteristic two.

\section{Introduction}

For a field \(k\) write \(b_k(X)=\sum_{i\geq 0}\dim_k H^i(X;k)\), with
unreduced singular cohomology. Write \(E_r=(\Z/p)^r\) and
\(T^r=(S^1)^r\). All actions on spaces below are continuous. A free action
has trivial stabilizers, and an almost free torus action has finite
stabilizers.

\begin{theorem}\label{thm:finite}
Let \(p\) be any prime and \(k\) any field of characteristic \(p\).
Every nonacyclic perfect complex over \(kE_3\) has total homology dimension
over \(k\) at least eight. If \(0\leq r\leq 3\) and \(E_r\) acts freely
on a nonempty finite CW complex \(X\), then
\[
b_{\F_p}(X)\geq 2^r.
\]
\end{theorem}

\begin{theorem}\label{thm:rational-space}
If \(0\leq r\leq 4\) and \(T^r\) acts almost freely on a nonempty finite
CW complex \(X\), then
\[
b_{\Q}(X)\geq 2^r.
\]
\end{theorem}

\begin{theorem}\label{thm:rational-model}
Let \(R=\Q[t_1,\ldots,t_4]\), with \(|t_i|=2\). Let \((R\otimes V,D)\)
be a unital commutative differential graded \(R\)-algebra, free as a graded
\(R\)-module on a nonnegatively graded vector space \(V\) containing the
unit. Write \(d\) for the differential on \(V\) obtained by reduction
modulo \(R^+=(t_1,\ldots,t_4)\). Suppose both \(H(V,d)\) and
\(H(R\otimes V,D)\) are finite-dimensional, and the unit survives in both.
Then
\[
\dim_{\Q} H(V,d)\geq 16.
\]
\end{theorem}

Theorem~\ref{thm:finite} uses a \(p\)-nilpotent matrix of constant Jordan
type on the projective plane. Its first and last cycles split off two line
bundles in the kernel. The proof of Theorem~\ref{thm:rational-model} instead
uses the image of the unit under three connecting homomorphisms on projective
three-space. A multiplication satisfying the Leibniz rule on a minimal
model identifies the image with a cup product, with coefficients in a
vector bundle. The alternating part of that product detects the rank of
the bundle.

Zoller~\cite[Theorem~3.12 and Conjecture~3.13]{ZollerTRC} gives the
relative Sullivan formulation of the toral rank conjecture. Puppe
\cite[Corollary~5.2 and Remark~5.3]{Puppe} obtains the toral rank bound
in the finite-dimensional free-action setting when the minimal
Hirsch--Brown model carries a differential graded algebra structure over
the polynomial ring. The projected product used here has a unit and
satisfies the Leibniz rule. We use it with a fixed parenthesization.
VandeBogert~\cite[Theorem~1.6]{VandeBogertFlags} gives a related rank
bound for projective flags with homology concentrated in one parity.
A related projective-space approach to rank four is described
in~\cite{ProofAtlas}.

For \(p=2\), the bound for finite free \(E_r\)-CW complexes through rank
three goes back to Gunnar Carlsson~\cite[Theorem~2]{Carlsson}, as recorded
by VandeBogert~\cite[Introduction and Table~1]{VandeBogert}.

In characteristic two, VandeBogert~\cite[Corollary B]{VandeBogert} proves
that a continuous action of \(E_r=(\Z/2)^r\) on a nonempty finite CW complex
has \(b_{\F_2}(X)\geq 2^{r-s}\), where \(s\) is the maximum rank of a
stabilizer. This gives the free-action bound in every rank at \(p=2\).
His Corollary~C gives the perfect-complex assertion of
Theorem~\ref{thm:finite} in characteristic two, by taking the finite group
to be \(E_3\).

Heller and Stephan~\cite[Sections 4--6 and Corollary~6.15]{HellerStephan}
translate the group-algebra problem into a problem about \(p\)-differential
modules and obtain the \(2^r\) bound through rank two over \(\F_p\).
For rank three at odd primes, Section~\ref{sec:matrix} supplies the
lower bound \(\ell_3\geq 4p\) for their matrix minimum. The proof below
also gives a direct reduction for perfect complexes and passes from
the algebraic bound to free continuous actions.

Allday and Puppe~\cite[Proposition~(1.1)]{AlldayPuppe} proved that
an almost free \(T^r\)-action on a nonempty connected finite CW complex gives
\(b_{\Q}(X)\geq 2r\) for \(r\geq1\) and
\(b_{\Q}(X)\geq 2(r+1)\) for \(r\geq3\).
See also Zoller~\cite[Section~1, arXiv v2, p.~2]{Zoller}.
A connected torus preserves every component, so these bounds apply
to any one component of a nonempty finite CW complex and hence to
the whole space. Together with \(b_{\Q}(X)\geq1\) for \(r=0\),
they give the \(2^r\) bound through rank three.
At rank four, Ben El Krafi, Hilali and Mamouni
\cite[Proposition~B]{BEKHM} treat manifolds of dimension less than
sixteen with rational toral rank four. Amann and Zoller
\cite[Theorem~A]{AmannZoller} treat actions with additional
formality hypotheses. The rank-four assertion of
Theorem~\ref{thm:rational-space} applies to all nonempty finite CW
complexes with an almost free \(T^4\)-action. Prior to Version~1 of the
present paper (December~21, 2026), Q.~Peng and P.~Wu~\cite{PengWuTRC4}
proved Halperin's toral rank conjecture in rank four for nonnegatively
graded commutative differential graded algebras over characteristic-zero
fields (anticipating Theorems~\ref{thm:rational-space}
and~\ref{thm:rational-model}); in a companion preprint~\cite{PengWuModP4}
they extended the \(T^4\) bound to fields of characteristic different from
two and proved the rank-four mod-\(p\) Carlsson bound \(b_{\F_p}(X)\ge16\)
for free \((\Z/p)^4\)-actions on finite CW complexes for all primes
\(p\ge17\). Our proofs of Theorems~\ref{thm:rational-space}
and~\ref{thm:rational-model} via vector bundles on \(\PP^3\) are
independent of~\cite{PengWuTRC4,PengWuModP4}, and Theorem~\ref{thm:finite}
treats \((\Z/p)^3\) at every prime \(p\) (including \(3\le p\le13\)).

\begin{theorem}\label{thm:exponent}
Let \(p\) be any prime. If \(E_r\) acts freely on a nonempty finite CW
complex \(X\), then
\[
b_{\F_p}(X)^{p-1}\geq p^r.
\]
\end{theorem}

VandeBogert~\cite[Introduction, p.~2, after Corollary~D]{VandeBogert}
announces joint work with Mark E.~Walker establishing this inequality
for every prime \(p\) and every nonempty finite simplicial set with a
simplicial \(E_r\)-action that is free in every degree.
Section~\ref{sec:exponent} proves the estimate for free continuous
actions by the diagonal quotient argument.

The \(2^r\) inequality for perfect complexes in Theorem~\ref{thm:finite}
has an essential rank restriction at odd primes. The rank-eight
Iyengar--Walker example, treated in Section~\ref{sec:example}, has
total homology dimension \(252<2^8\). It satisfies the numerical inequality
\(252^{p-1}\geq p^8\) for every odd prime.

\section{Two line summands on the projective plane}\label{sec:matrix}

Throughout this discussion let \(n\geq1\).
Write \(\OO(j)\) for the standard twist on \(\PP^n_k\).
We use the description of line bundles on projective space as twists,
the vanishing \(H^i(\PP^n_k,\OO(j))=0\) for \(0<i<n\) and all \(j\), and
Serre duality
\[
H^i(\PP^n_k,W(j))^\vee
\cong H^{n-i}(\PP^n_k,W^\vee(-n-1-j))
\]
for a vector bundle \(W\). The global sections of \(\OO(j)\) are the
degree-\(j\) homogeneous polynomials for \(j\geq 0\), and zero for \(j<0\).
See \cite[Corollary~II.6.17 and Theorem~III.5.1(a),(b)]{Hartshorne}
for line bundles and their cohomology. For the duality formula use
\cite[Theorem~III.7.1(c) and the proof of part~(a),
Propositions~III.6.3(c) and~III.6.7]{Hartshorne}.

\begin{lemma}\label{lem:two-lines}
Let \(p\geq 2\) be an integer and let
\(F=\bigoplus_{i=1}^{mp}\OO(c_i)\) on \(\PP^2_k\), with \(m>0\).
Let \(D:F\to F(1)\) satisfy \(D^p=0\), where \(D^j\) denotes the twisted
composite. Suppose \(D\) has rank \((p-1)m\) at every geometric point,
and that the matrix of constant terms at the affine cone vertex
satisfies \(D(0)^{p-1}=0\). Suppose that there are a column \(u:L\to F\)
and a row \(v:F\to N\) for line bundles \(L,N\), with \(Du=0\) and
\(v(1)D=0\), and that each of \(u,v\) has a nonzero constant entry in
homogeneous polynomial coordinates. Then \(m\geq 4\).
\end{lemma}

\begin{proof}
At a geometric point the nullity counts \(m\) Jordan blocks of length
at most \(p\). Their total length is \(mp\), so every block has length
\(p\). Thus all powers have constant rank, and their images and kernels are
subbundles. Put \(Z=\ker D\) and \(K_j=\ker D^j\). The fiber identities
\(\im D^{p-1}=\ker D\) and \(\ker D^{p-1}=\im D\) give a surjection
\begin{align*}
q&=D^{p-1}:F(1-p)\longrightarrow Z,\\
\ker q&=K_{p-1}(1-p)=\im\bigl(D:F(-p)\to F(1-p)\bigr).
\end{align*}
Choose a nonzero constant entry of \(u\). The corresponding projection,
divided by this entry, gives a left inverse \(a:F\to L\).
For a nonzero constant entry \(\beta\) of \(v\), let \(s:N\to F\)
be the corresponding coordinate inclusion divided by \(\beta\).
Then \(vs=1_N\).
Since \(v(1-p)\) vanishes on \(\ker q\), it
descends to \(b:Z\to N(1-p)\). Set \(w=q\,s(1-p)\).

The composite of \((u,w):L\oplus N(1-p)\to Z\) with
\((a|_Z,b)^{\mathsf t}\) has matrix
\[
\begin{pmatrix}1&aw\\bu&1\end{pmatrix}.
\]
The off-diagonal entries are sections of opposite twists \(\OO(e)\) and
\(\OO(-e)\). If \(e\ne 0\), one entry is zero since its twist is negative.
If \(e=0\), then \(aw=aD^{p-1}s(1-p)\) is constant and its value at the
vertex is zero by \(D(0)^{p-1}=0\). In this computation taking constant
terms commutes with matrix multiplication, since all entries are
polynomials. The determinant is one in either case.
Thus \(L\oplus N(1-p)\) is a direct summand of \(Z\), including when
\(L\cong N(1-p)\).

The rank of \(Z\) is \(m\), so \(m\geq 2\). If \(m\) were two or three, the
complement would have rank at most one and \(Z\) would be a sum of line
bundles. On full Jordan blocks the differential maps the kernel of \(D^j\)
onto the kernel of \(D^{j-1}\), with kernel \(Z\). Thus the sequences
\[
0\longrightarrow Z\longrightarrow K_j\xrightarrow{D}K_{j-1}(1)
\longrightarrow 0\qquad (2\leq j\leq p-1)
\]
give \(H^1(K_{p-1}(t))=0\) for all \(t\), starting with \(K_1=Z\) and using
the line-bundle vanishing. This also covers \(p=2\), when \(K_{p-1}=Z\).
The obstruction to lifting \(u:L\to Z\) through \(q\) lies in
\(H^1(K_{p-1}(1-p)\otimes L^\vee)=0\). A lift \(\widetilde u\) gives the
polynomial identity \(u=D^{p-1}\widetilde u\) between split bundles.
At the vertex it gives \(u(0)=0\), a contradiction.
\end{proof}

Let \(k\) be a field of characteristic \(p\), with algebraic closure
\(\bar k\). In Heller and Stephan~\cite[arXiv v2, Theorem~6.14]{HellerStephan},
\(\ell_3\) is the least positive multiple \(\ell\) of \(p\) for which
there exist integers \(c_1,\ldots,c_\ell\) and a strictly upper triangular
\(\ell\times\ell\) matrix \(D=(f_{ij})\) over \(\bar k[x_1,x_2,x_3]\)
whose entries are homogeneous of ordinary degrees \(c_i+1-c_j\)
and which satisfies
\[
D^p=0,\qquad D(0)^{p-1}=0,\qquad
\rk D(x)=(p-1)\ell/p\quad(0\ne x\in\bar k^3).
\]
Take \(u=e_1:\OO(c_1)\to F\) and
\(v=e_\ell^{\mathsf t}:F\to\OO(c_\ell)\).
Strict upper triangularity gives \(Du=0\) and \(v(1)D=0\),
and each coordinate map has an entry \(1\).
Lemma~\ref{lem:two-lines} gives \(\ell_3\geq4p\), so
\(2\ell_3/p\geq8\). The proof below constructs a matrix
satisfying Lemma~\ref{lem:two-lines} directly from a free complex.

\section{The rank-three bound}

\subsection{The algebraic assertion}
Let \(C\) be a bounded complex of finite free \(kE_3\)-modules with
nonzero homology, in homological grading. If \(\chi(C)\ne 0\), it is a
nonzero multiple of \(p^3\), since each chain group has dimension divisible
by \(p^3\). Then \(\sum_n\dim_k H_n(C)\geq |\chi(C)|\geq p^3\geq 8\).
If \(\chi(C)=0\), the even and odd homology dimensions both equal some
\(m>0\). We may extend scalars to the algebraic closure of \(k\), since
extension preserves these dimensions.

Expand \(C\) as a \(p\)-complex \((V,d)\) by the construction of
\cite[Sections 4--6]{HellerStephan}. Put \(p-1\) copies of \(C_{2i}\) in
degrees \(pi,\ldots,pi+p-2\) and one copy of \(C_{2i+1}\) in degree
\(pi+p-1\). The differential goes down by one degree, with identities
between repeated copies and the original boundary maps at their exits.
Every \(p\) consecutive steps contain two successive original boundaries,
with identities between them, so \(d^p=0\). Over the field, choose a
splitting of \(C\) into homology representatives and pairs with an
isomorphism as boundary. In the expansion a pair gives a string of
length \(p\) for each basis vector, an even homology generator gives a
string of length \(p-1\), and an odd generator gives a singleton.

Choose generators \(g_1,g_2,g_3\) of \(E_3\), let \(N_i=g_i-1\), and put
\[
S=k[x_1,x_2,x_3],\qquad |x_i|=-1,\qquad
D=d+U,\qquad U=\sum_{i=1}^3 x_iN_i
\]
on \(S\otimes_k V\). The displayed grading on \(S\) is the homological
grading. Ordinary polynomial degrees are nonnegative. The summands
commute and \(N_i^p=0\), so \(D^p=d^p+\sum_i x_i^pN_i^p=0\).
For a nonzero \(x\) over the algebraic closure, \(D(x)\) preserves the
filtration by increasing expanded degrees, and on the associated graded
it is \(U(x)\). On each free group-algebra summand, \(U(x)\) is
multiplication by a nonzero linear form in
\[
k[N_1,N_2,N_3]/(N_1^p,N_2^p,N_3^p),
\]
where the notation in the numerator denotes a polynomial ring.
The ideal of \(p\)-th powers of the three variables is invariant under
invertible linear changes of variables in characteristic \(p\). Taking
the form \(U(x)\) as the first variable exhibits each graded piece as
free over \(k[t]/(t^p)\), with \(t\) acting by \(U(x)\).
With \(t\) acting by \(D(x)\) on the filtered module, the extensions split
because the successive quotients are projective. Thus all Jordan blocks
of \(D(x)\) have length \(p\).

\subsubsection*{The column.}
Take the highest ordinary degree \(n\) with nonzero homology. Let its
expanded interval have top degree \(h\) and length \(q\in\{1,p-1\}\).
The augmentation ideal \(J\) of \(kE_3\) is nilpotent. Its last nonzero
power on \(H_n(C)\), allowing power zero, gives a nonzero invariant
homology class. Choose a representative \(z_0\) in the top copy of
that interval. We have \(d^qz_0=0\).

Seek \(z=\sum_{j\geq 0} z_j\) with \(D^qz=0\), with \(z_j\) homogeneous
of polynomial degree \(j\) and with coefficients in \(V_{h+j}\). After
killing orders below \(j\), let \(e_j\) be the order-\(j\) error in
\(D^q\sum_{i<j}z_i\). Its coefficients lie in \(\ker d^{p-q}\) in
expanded degree \(h-q+j\): applying \(D^{p-q}\) gives zero, and the
first possibly nonzero order of the result is \(d^{p-q}e_j\).
At order one the error is \(qUd^{q-1}z_0\). For each \(i\), the element
\(N_i z_0\) represents a boundary, so there is an ordinary chain
\(y_i\) one degree higher whose boundary is \(N_i z_0\).
Place \(y_i\) in the bottom copy of the interval above \(h\), in degree
\(h+1\). Applying \(d^q\) to it crosses the boundary and descends to the
bottom of the chosen interval. This gives
\(d^q y_i=N_i d^{q-1}z_0\) in that copy, so \(e_1\) can be removed.

For \(j\geq 2\) we use the quotient
\(\ker d^{p-q}/\im d^q\). On a string of length \(\ell\) with
\(de_i=e_{i-1}\) and \(de_1=0\), its representatives are
\[
e_{\max(1,\ell-q+1)},\ldots,e_{\min(\ell,p-q)}
\]
with an empty range giving zero. It vanishes on full strings. On short
strings it occurs at the bottom for \(q=p-1\) and at the top for \(q=1\).
At degree \(h-q+j\), with \(j\geq 2\), we are above the contributing
position \(h-q+1\) in the chosen interval and above the lower homology
intervals. Thus the error is in \(\im d^q\), and we solve
\(d^qz_j=-e_j\) coefficientwise. Boundedness of the expanded complex makes
the construction finite, since eventually both the correction degree and
the error degree exceed all degrees of \(V\).
The column \(D^{q-1}z\) is a \(D\)-cycle. At zero it is the bottom copy
of the chosen representative, which has nonzero class in
\(\ker d/\im d^{p-1}\) by the string decomposition.

\subsubsection*{The row.}
Apply the column construction to \(C_n^*=(C_{-n})^*\) with the transposed
boundary and the action \(g\mapsto g^{\mathsf t}\). Commutativity of
\(E_3\) makes this a representation, and in each degree it is free:
the transposed regular action is the dual regular action twisted by
inversion. The reversed expanded degree interval for \(C_{2i}\) is
\([-pi-p+2,-pi]\), the interval for \(C^*_{-2i}\) shifted by \(2-p\).
The reversed odd copy has degree \(-pi-p+1\), also the degree of the
expanded \(C^*_{-2i-1}\) shifted by \(2-p\).
Under this common shift the operator on the reversed expansion is
\(D^{\mathsf t}=d^{\mathsf t}+\sum_i x_iN_i^{\mathsf t}\). Hence the
dual column is a homogeneous row that kills \(D\) and has a nonzero
class in \(\ker d^{\mathsf t}/\im (d^{\mathsf t})^{p-1}\) at zero.

\subsubsection*{Cancellation.}
Lift the tops of the full strings at zero homogeneously to vectors
\(e_{a,0}\), and set \(e_{a,i}=D^i e_{a,0}\) for \(0\leq i<p\).
Together with homogeneous lifts of the remaining string basis vectors,
these form a basis over \(S\). Indeed, the determinant of the
change-of-basis matrix is homogeneous of degree zero, because the
multiset of basis degrees is unchanged. It is nonzero at zero, and
therefore a unit. Let \(\lambda_a\) extract the coordinate at
\(e_{a,p-1}\) in this basis. Define
\[
Q(y)=\sum_{a,i} e_{a,i}\lambda_a(D^{p-1-i}y).
\]
This degree-zero map fixes the full strings pointwise. In fact on
\(e_{b,j}\) the only surviving coordinate has \(a=b\) and \(i=j\).
Also,
\[
QD(y)=DQ(y)=\sum_{a,\,i\geq 1}e_{a,i}\lambda_a(D^{p-i}y),
\]
using \(D^p=0\). Thus \(Q\) is a \(D\)-equivariant retraction.
Applying \(1-Q\) to the other basis vectors gives a homogeneous basis
for the \(D\)-stable complement.

Project the column to this complement and restrict the row to it.
At zero each remains nonzero. A cycle supported on full strings is
a \((p-1)\)-st boundary on those strings, and the same holds in the
transposed complex. Since the direct summands are invariant, a
vanishing projected column or restricted row would contradict the
nonzero class constructed at zero.

The residual matrix has size \(m(p-1)+m=mp\). At zero it has only short
strings, so \(D(0)^{p-1}=0\). Away from zero its fibers are direct
summands of free \(k[t]/(t^p)\)-modules and are free over that local
ring. Thus the residual fibers have \(m\) blocks of length \(p\).
A basis vector of expanded degree \(c_i\) corresponds to \(\OO(c_i)\):
the \((i,j)\)-entry has ordinary polynomial degree \(c_i+1-c_j\).
The column and row likewise correspond to line maps as in
Lemma~\ref{lem:two-lines}. The residual matrix satisfies its hypotheses,
giving \(m\geq 4\) and total homology dimension \(2m\geq 8\).
Finally \(kE_3\) is local, so finitely generated projectives are free.
This proves the perfect-complex assertion of Theorem~\ref{thm:finite}.

\subsection{Free continuous actions}
Suppose \(E=E_3\) acts freely on \(X\) and put \(Y=X/E\). The quotient is
compact Hausdorff and the projection is a principal \(E\)-cover. Indeed,
freeness and the Hausdorff property give each point a neighborhood whose
distinct translates are disjoint. Choose a finite trivializing open
cover of \(Y\), with \(s\) members.

Let \(k=\F_p\). We first show that \(H^*(Y;k)\) is finite-dimensional.
The map \(X_{hE}=EE\times_E X\to Y\) has contractible fiber and is a
homotopy equivalence for this numerable bundle. For the Borel fibration
over \(BE\), the Serre spectral sequence has rows
\(H^*(E;H^j(X;k))\). The ring \(H^*(BE;k)\) is polynomial on \(r\)
generators of degree one for \(p=2\), and polynomial on \(r\) generators
of degree two tensored with an exterior algebra on \(r\) generators of
degree one for odd \(p\), here with \(r=3\). This follows from the cyclic
group cohomology calculation and Künneth. A finite \(kE\)-module has
a filtration by trivial one-dimensional quotients, by nilpotence of
the augmentation ideal. The long exact cohomology sequence and
Noetherianity of \(H^*(BE;k)\), applied inductively to that filtration,
give finite generation of each row over the base ring. There are
finitely many rows. All differentials in the module spectral sequence
are linear over the base ring up to grading signs, so its limiting
graded pieces are finitely generated. The filtration, indexed by the
bounded fiber degrees, is finite. Lifting generators of the pieces
shows that \(H^*(Y;k)\) is finitely generated over \(H^*(BE;k)\).

Over each trivializing set \(U\subset Y\) the Borel construction is
\(EE\times U\), and its map to \(BE\) factors through \(EE\).
Positive-degree classes from the base therefore vanish upon restriction
to each trivializing set. The relative cup product for this open cover
shows that a product of \(s\) such classes vanishes on \(Y\), since the
relative product takes values in the cohomology relative to the union.
The base-ring action thus factors through a finite-dimensional quotient
by the \(s\)-th power of the positive-degree ideal. Hence \(H^*(Y;k)\)
is finite-dimensional.

The singular chains of \(X\) are free over \(kE\), and reduction modulo
the augmentation ideal \(J\) gives the singular chains of \(Y\).
Every singular simplex of \(Y\) has a free \(E\)-orbit of lifts because
its domain is contractible. Split the reduced complex over \(k\) into
homology representatives and boundary pairs. Lift the homology basis
and the upper members of the pairs and use the actual boundaries of
those lifts for the lower members. The resulting vectors are a free
basis in each degree, including degrees with infinite bases. To see
this, the map from the free module on the listed vectors reduces to an
isomorphism. Lift an inverse on bases. Both composites differ from
the identity by maps into \(J\) times the corresponding module.
Such endomorphisms are nilpotent since \(J\) is nilpotent, so the
composites are invertible by finite geometric series.

The lifted boundary pairs span a contractible free subcomplex. The
quotient is bounded finite free since its basis is indexed by the
homology basis of \(Y\), finite by the preceding argument and field
duality. It has the homology of \(X\), which is nonzero since \(X\) is
nonempty. The algebraic assertion and field duality now give
\(b_k(X)\geq 8\). For \(r<3\), take the product with
\((S^1)^{3-r}\) and let each added cyclic factor rotate its own circle.
The action of \(E_3\) is free and the total Betti number is multiplied
by \(2^{3-r}\) by Künneth. This proves the remaining cases of
Theorem~\ref{thm:finite}.

\section{The rational bound in rank four}

\subsection{A minimal module and its product}
Use the notation of Theorem~\ref{thm:rational-model} and put
\(L=H(R\otimes V,D)\). Choose a graded splitting
\(V=H\oplus U\oplus dU\) in which \(H\) is a space of cycle representatives
containing \(1\), and \(d:U\to dU\) is an isomorphism of degree one.
There is a graded \(R\)-module decomposition
\[
R\otimes V=RH\oplus RU\oplus D(RU).
\]
Indeed, replacing \(du\) by \(Du\) is a unitriangular basis change.
Each correction contains positive polynomial degree and hence lowers the
degree of the \(V\)-factor by at least two relative to \(du\).
The inverse is locally finite by nonnegativity of the degrees in \(V\),
even if \(V\) is infinite-dimensional.

Define \(h\) by \(h(Du)=u\) and \(h=0\) on \(RH\oplus RU\), extending
\(R\)-linearly. Then \(P=1-Dh-hD\) commutes with \(D\), kills
\(RU\oplus D(RU)\), and equals the identity modulo that subcomplex.
The subcomplex is contractible because \(D:RU\to D(RU)\) is an
isomorphism of degree one. It follows that \(P^2=P\) and its image \(M\)
is a complex free on \(P(H)\), identified with \(H\) by projection to
\(RH\) on generators. Its cohomology is \(L\). Its differential
\(\partial=D|_M\) is zero modulo \(R^+\), since \(Dx\) for a representative
\(x\in H\) lies in \(R^+(R\otimes V)\) and \(P\) is \(R\)-linear.
The unit survives literally as \(P(1)=1\). The product
\[
x*y=P(xy)\qquad(x,y\in M)
\]
is \(R\)-bilinear, has unit \(1\), and satisfies Leibniz by the chain-map
identity for \(P\). All multiplication on \(M\) below uses only these
properties, with a fixed parenthesization.

Write \(\max\deg\) for the highest nonzero degree of a bounded nonzero
graded space. We claim
\begin{equation}\label{eq:top}
\max\deg H=\max\deg L+4.
\end{equation}
Tensor \(M\) with the Koszul algebra on degree-one generators \(e_i\)
with \(de_i=t_i\) for \(1\leq i\leq 4\). The augmentation of this tensor
product to \(M/R^+M\) is a quasi-isomorphism. Indeed, filter by
increasing \(M\)-generator degree, which \(\partial\) strictly lowers
because it has coefficients in \(R^+\). On each associated quotient,
the assertion is the Koszul resolution of \(R/R^+\) tensored with a
graded free module with zero differential.
In the filtration by increasing exterior length, the first cohomology
page is \(L\otimes\Lambda(e_1,\ldots,e_4)\). The corner at maximal
\(L\)-degree and exterior length four receives no differential, since
there is no higher exterior length. An outgoing differential lowers
exterior length and raises total degree by one, so its target would lie
above the maximal \(L\)-degree. No entry on this page has total degree
higher than that corner. The two filtrations are finite, proving
\eqref{eq:top}.

\subsection{The bundles of cycles}
On \(\PP^3_\Q\) set
\[
F=\bigoplus_i H^{2i}\otimes_\Q\OO(-i),\qquad
G=\bigoplus_i H^{2i+1}\otimes_\Q\OO(-i),
\]
where \(H^j\) denotes the degree-\(j\) part of the representative space
\(H\). The two halves of \(\partial\) are \(F\to G\) and \(G\to F(1)\),
with each nonzero entry of positive polynomial degree. The sheaf complex
is exact since \(L\) is finite-dimensional and hence supported at the
irrelevant ideal.

For each \(i\) choose \(N\) large enough that \(t_i^N1\) is a boundary,
say \(\partial y_i=t_i^N1\) with \(y_i\in M^{2N-1}\).
On the standard affine open \(U_i=D_+(t_i)\), the section
\(u_i=y_i/t_i^N\) lies in \(G(-1)\) and \(\partial u_i=1\).
There, multiplication on the left by \(u_i\) contracts the sheaf complex:
\(\partial(u_i*x)+u_i*\partial x=x\) by Leibniz and the odd degree
of \(u_i\). In particular the complex is exact on fibers, the kernels
\(A\subset F\) and \(B\subset G\) are vector bundles, and the sequences
\begin{equation}\label{eq:sequences}
0\longrightarrow A\longrightarrow F\longrightarrow B\longrightarrow 0,
\qquad
0\longrightarrow B\longrightarrow G\longrightarrow A(1)\longrightarrow 0
\end{equation}
are locally split. With \(a=\rk A\) and \(b=\rk B\), both \(F\) and \(G\)
have rank \(a+b\).

For all integers \(j\) we have
\begin{equation}\label{eq:cohomology}
L^{2j}\cong H^1(B(j-1))\cong H^2(A(j-1)),
\qquad
L^{2j+1}\cong H^1(A(j)).
\end{equation}
To see the even identity, use \(\Gamma(F(j))=M^{2j}\) and the kernel
\(\Gamma(A(j))\) of its differential. The cokernel of
\(\Gamma(G(j-1))\to\Gamma(A(j))\) is \(H^1(B(j-1))\), since
\(H^1(G(j-1))=0\). The first sequence of \eqref{eq:sequences} gives
the isomorphism with \(H^2(A(j-1))\) by the vanishing of both
\(H^1(F(j-1))\) and \(H^2(F(j-1))\).
For the odd identity, use the cokernel of
\(\Gamma(F(j))\to\Gamma(B(j))\) and \(H^1(F(j))=0\).
These identifications include negative degrees, where \(L\) is zero.

\subsection{The odd cycle bundle has rank at least four}
The successive connecting homomorphisms in twists of
\eqref{eq:sequences} give
\begin{equation}\label{eq:three-maps}
1\longmapsto \alpha\in H^1(B(-1))
\longmapsto \beta\in H^2(A(-1))
\longmapsto \gamma\in H^3(B(-2)).
\end{equation}
The first image represents the nonzero unit by \eqref{eq:cohomology}.
The second map is an isomorphism. The third is injective because
\(H^2(G(-2))=0\). Hence \(\gamma\ne 0\).

Use the affine cover \(U_i=D_+(t_i)\) and the primitives \(u_i\)
chosen above. This cover and its finite intersections are affine, so
Čech cohomology computes the sheaf cohomology of the bundles in
\eqref{eq:sequences}~\cite[Theorem~III.4.5]{Hartshorne}. The differences \(a_{ij}=u_j-u_i\) represent
\(\alpha\). For any cycle-valued Čech \(q\)-cocycle
\(z_{i_0\ldots i_q}\), a lift through the appropriate differential in
\eqref{eq:sequences} is \(u_{i_0}*z_{i_0\ldots i_q}\), with the
prescribed twist, because \(\partial u_{i_0}=1\) and
\(\partial z_{i_0\ldots i_q}=0\). Its Čech coboundary has entries
\[
(u_{i_1}-u_{i_0})*z_{i_1\ldots i_{q+1}},
\]
since the terms with coefficient \(u_{i_0}\) combine by the cocycle
identity. Thus the last two maps of \eqref{eq:three-maps} are given
by cupping on the left with \(\alpha\) and multiplying the
coefficients. Products of cycles give bundle maps \(B\otimes B\to
A(1)\) and \(B\otimes A\to B\). In particular \(\gamma=f_*(T)\),
where
\begin{gather*}
T=\alpha\smile\alpha\smile\alpha\in H^3(B^{\otimes3}(-3)),\\
f:B^{\otimes3}\longrightarrow B(1),\qquad f(x\otimes y\otimes z)=x*(y*z).
\end{gather*}
The map on cohomology includes the twist by \(\OO(-3)\).

The two adjacent transpositions of the ordinary tensor factors send
\(T\) to \(-T\). One can see the sign directly on Čech cochains: the
coboundary of \(a_{ij}\otimes a_{ij}\) on the triple \(ijk\) is
\[
-a_{ij}\otimes a_{jk}-a_{jk}\otimes a_{ij}
\]
by \(a_{ik}=a_{ij}+a_{jk}\). Cupping with the remaining cocycle on
either side gives the adjacent transpositions. The sign comes from
Čech degree one, with the internal parity kept separate. Over \(\Q\)
the alternating projector therefore fixes \(T\). If \(b<3\), its
alternating summand in cohomology is zero because \(\Lambda^3B=0\),
contradicting \(\gamma\ne 0\).

If \(b=3\), contraction gives the bundle isomorphism
\[
\Lambda^2 B^\vee(1)\ \cong\ \mathcal Hom(\Lambda^3 B,B(1)).
\]
It is given in a frame by the formula
\[
\lambda\longmapsto
\bigl[x\wedge y\wedge z\mapsto
\lambda(x,y)z+\lambda(y,z)x+\lambda(z,x)y\bigr].
\]
The three basis two-forms go to maps taking a volume element to basis
vectors, which proves the isomorphism. Apply it to the alternating
part of \(f\). On \(T\) each cyclic term of this expression has the
same image since the cyclic permutations are even. The first term
has image given by the cup of
\(\lambda_*(\alpha\smile\alpha)\in H^2(\OO(-1))\) with \(\alpha\),
by naturality and associativity of the ordinary coefficient cup
product in cohomology. Here \(\lambda\) maps \(B^{\otimes2}(-2)\) to
\(\OO(-1)\). Since \(H^2(\OO(-1))=0\), all three images vanish.
The normalization of the alternating projector has no effect on
this vanishing. It follows that \(\gamma=0\), again a contradiction.
Therefore \(b\geq 4\).

\subsection{The even cycle bundle has rank at least four}
The inclusion of the unit splits in \(A\) by the projection of \(F\)
onto its unit coordinate. Write \(A=\OO\oplus A'\).
By \eqref{eq:cohomology}, \(H^2(A'(-1))\cong L^0\ne 0\).
Consequently \(A'\) has rank at least two.

Suppose \(A'\) has rank two. Write \(\det A'=\OO(c)\).
The wedge pairing gives \((A')^\vee\cong A'(-c)\). Serre duality on
\(\PP^3_\Q\) gives, for every integer \(j\),
\[
(L^{2j})^\vee\cong H^2(A'(j-1))^\vee
\cong H^1(A'(-c-3-j))\cong L^{2(-c-3-j)+1}.
\]
In the first and last identifications the \(\OO\) summand of \(A\)
has vanishing intermediate cohomology.
Put \(s=-c-3\). The unit in degree zero gives \(L^{2s+1}\ne0\),
so \(s\geq 0\). Even degrees above \(2s\) pair with negative odd
degrees, and odd degrees above \(2s+1\) pair with negative even
degrees. Thus the highest degree of \(L\) is odd. By \eqref{eq:top},
the highest generator degree of \(M\) is also odd, say \(2h+1\)
with \(h\geq 0\).

The coordinate of one such generator gives a projection
\(G\to\OO(-h)\). This kills \(B=\im(F\to G)\), since minimality
strictly lowers generator degree and no generator has a higher degree.
The projection therefore factors through \(A(1)\), where it has a
section obtained by including the coordinate in \(G\) and composing
with \(G\to A(1)\). Untwisting yields a split surjection
\(A\to\OO(-h-1)\). It vanishes on the unit because
\(H^0(\OO(-h-1))=0\). Projecting the section off the unit gives a
splitting of \(A'\to\OO(-h-1)\), with line-bundle kernel.
This makes \(A'\) a sum of lines and contradicts
\(H^2(A'(-1))\ne0\). Thus \(a\geq 4\).
Finally,
\[
\dim_\Q H=\rk F+\rk G=2(a+b)\geq 16,
\]
which proves Theorem~\ref{thm:rational-model}.

\begin{remark}\label{rem:models}
In the construction above the generators \(P(H)\cong H(V,d)\)
have nonnegative degrees. For the standalone version, let
\((M,\partial)\) be a finite minimal semifree differential
\(R\)-module on generators of nonnegative degrees. Suppose that
\(0<\dim_{\Q} H(M,\partial)<\infty\) and that \(M\) has an
\(R\)-bilinear product of degree zero satisfying the Leibniz rule
with a two-sided unit \(1\in M^0\). Then \(\rk_R M\geq16\).
Indeed, Leibniz applied to \(1*1\) gives \(\partial 1=0\).
A primitive of \(1\) would contract \(M\) by left multiplication.
Thus \(1\) survives in cohomology, and since \(R^0=\Q\) and
all generators have nonnegative degrees, it can be chosen as
one of the degree-zero generators. With \(H=M/R^+M\) and
\(L=H(M,\partial)\), the Koszul filtrations give \eqref{eq:top},
and the two bundle rank estimates apply with the given product.
For a relative model with fewer than four variables, tensor
with one ordinary Koszul algebra \(de=t\), \(|e|=1,\ |t|=2\), for
each missing variable. Each such factor has total cohomology \(\Q\),
and its reduction modulo \(t\) has a two-dimensional cohomology
algebra. This gives the \(2^r\) bound for the same relative model
hypotheses over \(\Q[t_1,\ldots,t_r]\), for \(0\leq r<4\).
\end{remark}

\subsection{Almost free torus actions}
A connected torus preserves each component of \(X\). Let \(X_0\) be
a component for a \(T^4\)-action as in Theorem~\ref{thm:rational-space}.
The Borel fibration \(X_0\to (X_0)_{hT^4}\to BT^4\) has simply
connected base with rational cohomology of finite type. We use the
relative Sullivan fiber theorem: for such a base and path-connected
fiber, the fiber algebra of a relative Sullivan model of the projection
models the fiber. In this case there is a relative model
\[
R\longrightarrow (R\otimes\Lambda W,D)\longrightarrow(\Lambda W,d)
\]
with cohomology of the middle algebra equal to Borel cohomology and
cohomology of the fiber algebra equal to \(H^*(X_0;\Q)\).
See \cite[Theorem 15.3]{FHT} and \cite[Section 12]{FH}. The simple
connectivity hypothesis concerns \(BT^4\), with no nilpotence
hypothesis on \(X_0\).

Hsiang's criterion in the form of \cite[Theorem 2.1]{AmannZoller}
gives finite-dimensional \(H^*((X_0)_{hT^4};\Q)\) for an almost free
action of a torus on a compact finite CW complex. Both cohomologies
contain the nonzero unit, and the fiber cohomology is finite-dimensional
because \(X_0\) is a finite CW complex. Apply
Theorem~\ref{thm:rational-model} with \(V=\Lambda W\) to obtain
\(b_{\Q}(X_0)\geq 16\), hence \(b_\Q(X)\geq 16\).

For \(r<4\), use the action of \(T^4=T^r\times T^{4-r}\) on
\(X\times T^{4-r}\), with translation on the added torus. The
stabilizers stay finite, and Künneth multiplies \(b_\Q(X)\) by
\(2^{4-r}\). This proves Theorem~\ref{thm:rational-space}.
For a nilpotent finite CW complex the same bound applies when a
finite CW representative of its rational homotopy type admits such
an action, since rational Betti numbers are unchanged under rational
homotopy equivalence.

\section{The diagonal quotient estimate}\label{sec:exponent}

\begin{proof}[Proof of Theorem~\ref{thm:exponent}]
Put \(E=E_r\), \(k=\F_p\) and \(Y=X/E\).
We may work with a finite simplicial model of the covering \(X\to Y\).
A finite CW complex is a compact metrizable absolute neighborhood
retract: disks and spheres are absolute neighborhood
retracts~\cite[Corollary~3.5]{Hanner}, and one attaches the cells
inductively by adjunction along a compact absolute neighborhood
retract~\cite[Theorem~8.2]{Hanner}. Covering charts make \(Y\) locally
an absolute neighborhood retract, and it is compact metrizable. It is
thus an absolute neighborhood retract by Hanner's local
theorem~\cite[Lemma~3.1 and Theorems~3.2--3.3]{Hanner}, and it is
homotopy equivalent to a compact, hence finite, polyhedron by West's
theorem~\cite[Corollary~(5.3)]{West}. Pull the cover back along a homotopy
equivalence from such a polyhedron to \(Y\). Covering homotopy lifting
gives a homotopy equivalence on total spaces, equivariant for the
deck action. Subdividing the base so that each simplex lies in a
trivializing open set gives a finite simplicial covering with the
deck action simplicial. We use \(X\) and \(Y\) for this model.

Let \(W=X^p/\Delta E\), where \(E\) acts simultaneously on every
factor, and let \(\sigma\) cyclically shift the factors. It commutes
with \(\Delta E\), so it acts on \(W\), with \(\sigma^p=1\). For
the shift \((x_1,\ldots,x_p)\mapsto(x_2,\ldots,x_p,x_1)\), a fixed
orbit has a representative
\((x,gx,\ldots,g^{p-1}x)\) for some \(g\in E\). Indeed, the shift
of a representative equals its translate by a single element \(g\).
Freeness makes this element unique, and the last cyclic equation
holds because \(g^p=1\). A change of representative leaves \(g\)
unchanged by commutativity. Conversely every such twisted diagonal
gives fixed points. For fixed \(g\), the map from \(X\) to this
diagonal induces a continuous bijection from \(Y\) to its image
in \(W\). Since \(Y\) is compact and \(W\) Hausdorff, this is a
homeomorphism onto a closed subspace. The images for distinct
\(g\) are disjoint, so \(W^{C_p}\) is the disjoint union of \(p^r\)
copies of \(Y\).

For the cellular Smith inequality, take the barycentric subdivision
of the product cell structure on \(X^p\). A group element stabilizing
a simplex of this subdivision fixes it pointwise, because the
simplex is a strictly increasing chain of faces with different
dimensions. The descending cell structure on \(W\) has the same
property for the cyclic action: a stabilized cell lifts to a
simplex stabilized by \(\sigma\) followed by some diagonal
translation, and that composite fixes it pointwise. Thus fixed
cells form the fixed subcomplex, and all other cell orbits have
size \(p\).

For completeness use cellular chains over \(k\) and set \(T=1-\sigma\)
and \(C_j=\im T^j\) for \(1\leq j<p\). Each nonfixed cell orbit gives
a regular \(k[C_p]\)-module, while the fixed cells have trivial action.
It follows that
\(\ker T^j=C_*(W^{C_p};k)\oplus C_{p-j}\) as chain complexes. In
fact the equality holds degreewise on every orbit, the fixed
subcomplex is closed under the boundary, and \(C_{p-j}\) is a
subcomplex since \(T\) commutes with the boundary. The exact sequence
with quotient \(C_j\) now gives
\[
b_k(W^{C_p})+\dim_k H(C_{p-j})\ \leq\
b_k(W)+\dim_k H(C_j),
\]
where \(\dim_k H\) means total homology dimension.
Add the inequalities for \(j\) and \(p-j\) to obtain
\(b_k(W^{C_p})\leq b_k(W)\).

The first-coordinate map \(W\to Y\) is the bundle associated to the
principal cover \(X\to Y\) with fiber \(X^{p-1}\). The monodromy in
each fiber cohomology degree factors through \(E\), so the
corresponding local system has a filtration with trivial
one-dimensional quotients by the nilpotence of the augmentation
ideal.
For such a coefficient system of dimension \(d\), induction along
this filtration using the long exact sequences bounds the total
dimension of its cohomology on \(Y\) by \(d\,b_k(Y)\).
The Serre spectral sequence, applied componentwise if needed, and
Künneth for the fiber therefore yield
\[
p^r b_k(Y)=b_k(W^{C_p})\leq b_k(W)\leq
b_k(Y)b_k(X)^{p-1}.
\]
Cancel \(b_k(Y)\), which is finite and positive, to finish.
\end{proof}

\section{The odd-characteristic example for perfect complexes}\label{sec:example}

For each odd prime \(p\), each field \(k\) of characteristic \(p\)
and each \(r\geq8\), Iyengar and Walker construct a bounded finite
free complex over \(k[E_r]\) of total homology dimension
\(2^r-2^{r-6}\)~\cite[Theorem~3.1 and proof of Corollary~3.2]{IW}.
In rank eight this dimension is \(252\)~\cite[proof of Corollary~2.3]{IW}.
We give their construction up to an overall shift and compute the
dimension by counting ranks on squarefree monomials.
Let \(p\) be odd, \(k=\F_p\), and write
\[
\mathcal A=k[E_8]=k[x_1,\ldots,x_8]/(x_1^p,\ldots,x_8^p),
\qquad x_i=g_i-1.
\]
Let \(K\) be the homological Koszul complex on \(x_1,\ldots,x_8\)
over \(\mathcal A\), with exterior generators \(e_i\) in degree one
and \(de_i=x_i\). The cycles \(z_i=x_i^{p-1}e_i\) generate
\(H(K)=\Lambda_k(z_1,\ldots,z_8)\) by the tensor decomposition
into the one-variable Koszul complexes. In one variable the
cokernel of multiplication by \(x_i\) is \(k\), and the kernel is
spanned by \(x_i^{p-1}e_i\).

Set \(w=z_1z_2+z_3z_4+z_5z_6+z_7z_8\). Multiplication by \(w\)
is a chain map \(\Sigma^2 K\to K\), with \((\Sigma K)_n=K_{n-1}\).
Let \(P\) be its mapping cone. It is a bounded finite free complex
over \(\mathcal A\), and the long exact sequence of the cone gives
\[
\dim_k H(P)=2\bigl(256-\rk_k L_w\bigr),
\]
where \(L_w\) is multiplication by \(w\) on the full exterior
homology algebra. Indeed the total dimensions of the kernel and
cokernel of \(L_w\) are both \(256-\rk_k L_w\).

Group the eight exterior generators into the four indicated pairs.
For each monomial fix the pairs with exactly one generator
selected and the particular generator in each such pair.
Multiplication by \(w\) preserves that subspace. On the other
\(a\) pairs it is the raising operator on squarefree monomials in
\(a\) commuting square-zero variables, multiplying by their sum.
For \(a=0\) its rank is zero, and for \(a=1\) the rank is one.
For \(a=2\) the two successive nonzero degree maps each have
rank one. For \(a=3\) the first and last degree maps each have
rank one, and the middle \(3\times3\) incidence matrix from
singletons to pairs has determinant \(\pm 2\), so the total
rank is \(1+3+1=5\). For \(a=4\), the first and last degree
maps again have rank one. The map from singletons to pairs
has rank four, since kernel coordinates satisfy \(u_i+u_j=0\)
for all \(i\ne j\) and \(2\) is invertible. The map from pairs
to triples has the same rank by complementation and transpose.
Thus the total rank for \(a=4\) is \(1+4+4+1=10\).
Summing over the choices of pairs and the singleton selections gives
\[
\rk_k L_w
=10+\binom41\,2\cdot5+\binom42\,2^2\cdot2+
\binom43\,2^3\cdot1=130.
\]
It follows that \(\dim_k H(P)=252<256=2^8\) for every odd prime.

Tensoring with the ordinary Koszul complex on the variables for a
complementary elementary abelian group of rank \(r-8\) gives total
homology dimension \(252\cdot 2^{r-8}\) in rank \(r\geq 8\).
Tensoring \(m\) independent copies of the rank-eight example over
\(k\) gives a bounded finite free complex in rank \(8m\) with
total homology dimension \(252^m\), by Künneth. Its ratio to
\(2^{8m}\) is \((252/256)^m\), which tends to zero.
For the separate exponent comparison, \(3^{(p-1)/2}\geq p\) for
odd \(p\geq 3\), by induction in steps of two starting at \(p=3\).
Thus \(p^{8/(p-1)}\leq 3^4=81<252\), as asserted in the
introduction.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing. The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\end{document}